\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,booktabs,tikz,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\R}{\mathbb R}

\author{Pragyaan Gaur}
\address{Department of Physics, National Institute of Technology Agartala, Jirania, Agartala, Tripura 799046, India}
\email{pragyaangaur12@gmail.com}
\date{15 December 2026}
\begin{document}
\title[Seven segments and weighted polygonal arcs]{Seven connected segments in space and the\\ optimal convex arc with prescribed steps}
\begin{abstract}
We determine the largest volume of the convex hull of a convex
polygonal arc in three-space with arbitrary prescribed step lengths.
The answer is a symmetric scalar minimization. A construction with chords
of a circle gives the maximizing directions. For seven connected
segments we prove a sharp bound in terms of the quadratic mean of
the lengths, and deduce Gori's conjecture for an explicit region
containing equal lengths. The upper bound uses a computer-assisted
classification of determinant signs by interval recursions and
exact inertia tests.
\end{abstract}
\maketitle

\section{Two optimization problems}

Let $l_0,\ldots,l_{n-1}$ be positive, $n\ge3$. Write $C(l)$ for
the maximum hull volume of an injective nonnegative convex polygonal
arc in $\R^3$ with these successive step lengths. Here convexity
means that the oriented volumes on increasing quadruples of vertices
are nonnegative, with some positive. Write $M(l)$ for the largest
hull volume among all connected systems of segments of these lengths,
with no condition on the intersections. Gori's Conjecture 1.9
\cite{G} asks whether an arc is always optimal, allowing the lengths
to be reordered. See also \cite[Section II.4]{K}.

\begin{theorem}\label{arc}
For $r_i>0$ let $\lambda(r)$ be the unique positive solution of
\begin{equation}\label{angle}
 \sum_{i=0}^{n-1}\arctan(r_i^2/\lambda)=\pi .
\end{equation}
Then
\begin{equation}\label{min}
 6C(l)=\min_{\sum_i l_i^2/r_i^2=3}
       \left(\sum_i r_i^2\right)^{1/2}\lambda(r).
\end{equation}
The maximizing arc may be chosen strictly positive on all increasing
triples of steps. In particular, $C(l)$ is independent of the order.
\end{theorem}

For equal lengths this gives the polygonal formula of
Nudel'man \cite{N}. Our use of the formula is to compare the convex
arc with arbitrary connected arrangements. Put
$R^2=\sum_i l_i^2/n$, $P=\prod_i l_i$ and
$B=7\cot^2(\pi/7)$.

\begin{theorem}\label{seven}
For seven connected segments in space,
\[
 6M(l)\le (7R^2/3)^{3/2}\sqrt B .
\]
Equality holds for equal lengths. More precisely,
\begin{equation}\label{two}
 6M(l)\le\max\{6C(l),\,(7R^2/3)^{3/2}\sqrt{30}\}.
\end{equation}
Consequently $M(l)=C(l)$ whenever
\begin{equation}\label{product}
 \left(P/R^7\right)^{6/7}\ge 30/B .
\end{equation}
\end{theorem}

The integer $30$ comes from removing five of the thirty-five
determinants in a volume estimate. Some sign arrangements do not
allow five removals. For these we use a matrix with seven rows
whose third largest eigenvalue gives a bound even when more than
thirty terms remain. The argument extends the six-segment method
of \cite{S}. The proof of Theorem~\ref{arc} is independent of the
finite verification.

\section{A projected skew matrix}

For an alternating three-form $F$ on $\R^n$ define its comass
$\|F\|_*$ as the largest absolute value on an orthonormal triple.
Write $F_r$ for the form with increasing coefficients $r_i r_j r_k$.
Let $K$ be skew symmetric with entries $r_i r_j$ above the
diagonal, and let $\Pi$ project orthogonally onto $r^\perp$.

\begin{lemma}\label{comass}
One has $\|F_r\|_*=\|r\|\lambda(r)$. There is an orthonormal
maximizing triple with all increasing three-column determinants
strictly positive.
\end{lemma}
\begin{proof}
Identify vectors with covectors. Expanding on three coordinate
vectors gives $F_r=r\wedge K$. In any three-space choose two
orthonormal vectors $v,w$ perpendicular to $r$ and complete them
by $u$. Then $F_r(u,v,w)=(r^tu)v^t K w$. The comass therefore
equals $\|r\|$ times the norm of $\Pi K\Pi$, with equality at
$u=r/\|r\|$ and a maximizing pair in $r^\perp$.

To compute this norm take a nonzero eigenvalue $\mathrm i\mu$,
$\mu>0$, and a complex eigenvector $z$ perpendicular to $r$.
Thus $Kz=\mathrm i\mu z+c r$. Set
\[
 h_j=\sum_{k\ge j}r_kz_k-\sum_{k<j}r_kz_k-c.
\]
The equation at $j$ gives
\[
 (\mathrm i\mu+r_j^2)z_j=r_j h_j,\qquad
 h_{j+1}=\frac{\mathrm i\mu-r_j^2}{\mathrm i\mu+r_j^2}h_j,\qquad
 h_n=h_0 .
\]
Conversely, starting with $h_0=1$, the closing condition implies
$\sum r_jz_j=0$ by telescoping $h_j-h_{j+1}=2r_jz_j$.
With $c=-1$ this gives the required eigenvector.
The factors have arguments $2\arctan(r_j^2/\mu)$, all in $(0,\pi)$.
The largest positive $\mu$ giving a full number of turns therefore
satisfies \eqref{angle}. Strict monotonicity and $n>2$ give existence
and uniqueness of this root. Since $\Pi K\Pi$ is skew symmetric,
this is its norm.

For $\mu=\lambda$ the $h_j$ make one positive turn on the unit
circle. The real and imaginary parts of $z$ are orthogonal and
of equal norm, since skew symmetry gives $z^tz=0$. Normalize
them by the same positive factor to get $v,w$. They satisfy
$\Pi K\Pi w=\lambda v$. Moreover
\[
 \frac{z_j}{r_j}=\frac{h_j+h_{j+1}}{2\mathrm i\lambda}.
\]
Thus after dividing column $j$ of the row frame $(u,v,w)$ by
$r_j$, its first coordinate is constant positive and its other
two coordinates are obtained from a side midpoint of the inscribed
polygon by a common rotation and dilation. Each midpoint is
uniquely exposed among the midpoints by the line of its own side.
They occur in positive cyclic order. This proves strict positivity.
\end{proof}

\section{Prescribing the individual lengths}

\begin{proof}[Proof of Theorem~\ref{arc}]
Write $A$ for the matrix of step columns and $D=\operatorname{diag}(r)$.
For a nonnegative convex arc the volume formula of Nudel'man
\cite{N}, stated as Theorem 1.3 in \cite{G}, gives six times the
volume as the signed sum of the increasing minors of $A$.
Equivalently we evaluate $F_r$ on the rows of $X=AD^{-1}$.
Under the constraint in \eqref{min} the squared row norms sum to
three. Orthogonalization and the arithmetic--geometric mean give
\[
 |F_r(X)|\le \sqrt{\det(XX^t)}\,\|F_r\|_*\le\|F_r\|_* .
\]
Here and below evaluation on a matrix means evaluation on its rows.
The upper bound holds for the absolute signed sum of any steps,
independently of convexity.

The constraint implies $r_i\ge l_i/\sqrt3$. Hence $\lambda(r)$
is bounded away from zero by monotonicity in \eqref{angle}. The
objective tends to infinity with $\|r\|$, so an interior minimum
exists. Write $H(r)=\|r\|\lambda(r)$, a smooth function by
\eqref{angle}. At a minimizer take the maximizing row frame $Q$
of Lemma~\ref{comass}. Let $q_i$ be column $i$ of $Q$.

We claim that
\begin{equation}\label{leverage}
 \partial_{\log r_i}\log H(r)=\|q_i\|^2 .
\end{equation}
Indeed, for fixed $Q$ the function $F_s(Q)$ touches $H(s)$ from
below at $s=r$. Replacing $r_i$ by $r_i e^t$ in $F_r(Q)$ is
equivalent to multiplying column $i$ of $Q$ by $e^t$, giving a
matrix $Q_t$. At fixed $r$ we have
\[
 F_r(Q_t)\le H(r)\sqrt{\det(Q_tQ_t^t)}
 =H(r)\sqrt{1+(e^{2t}-1)\|q_i\|^2}.
\]
This too is equality at zero. Differentiating both contacts gives
\eqref{leverage}.

Stationarity now reads $\|q_i\|^2=2\alpha l_i^2/r_i^2$ for a
common multiplier. Both the frame and the constraint have sum
three, so $2\alpha=1$. The matrix $A=QD$ therefore has exactly
the prescribed lengths. Its path is injective because the first
coordinate increases. Each oriented vertex determinant is a sum
of positive step determinants, by multilinearity on the three
successive disjoint blocks between its four vertices. This gives
the required arc. Symmetry of \eqref{angle} and \eqref{min} gives
order independence.
\end{proof}

The minimizer can be found by convex optimization. In variables
$x_i=\log r_i$, minimize
\[
 \log H(e^x)+\frac32\log\left(\frac13\sum_i l_i^2e^{-2x_i}\right).
\]
This removes the constraint by homogeneity. The first term is the
supremum of $\log F_{e^x}(Q)$ over orthonormal frames with positive
increasing minors, by Lemma~\ref{comass}. Each such function is
convex by H\"older's inequality applied to a positive sum of
exponentials. The second term is strictly convex modulo common
translations by the equality condition in H\"older's inequality.
Thus the normalized minimizer is unique.

For equal lengths $L$, symmetry gives $r_i=L\sqrt{n/3}$ and
$\lambda=r_i^2\cot(\pi/n)$. In particular
\begin{equation}\label{equal}
 6C(L,\ldots,L)=(nL^2/3)^{3/2}\sqrt n\cot(\pi/n).
\end{equation}
The maximizing directions in this case are
\[
 b_j=\frac1{\sqrt3}\left(1,\sqrt2\cos(2\pi j/n),
                    \sqrt2\sin(2\pi j/n)\right)
\]
up to a common rotation, by the constant ratio in the recurrence.

The construction also gives uniqueness up to isometry for a fixed
order. In fact, any maximizing arc must have $XX^t=I$ by equality
in the trace estimate. Its row space contains $r$ by equality in
the wedge estimate. The recurrence determines the complex
eigenvector for $\mathrm i\lambda$ from one initial value, so
the top real invariant plane of $\Pi K\Pi$ is unique. The two
remaining row directions span that plane, since equality in the
operator norm estimate forces them to be a maximizing pair.
Thus the row space of $X$ is fixed. Two orthonormal bases of it
differ by an orthogonal transformation of the ambient three-space.
This argument concerns convex arcs, leaving open possible additional
connected maximizers.

\section{Projection estimates for trees}

We recall the geometric reduction of \cite{S} so that the
certification below can be checked directly. For a connected system
choose a spanning tree of the intersection graph and mark the
parameters of each chosen meeting on both participating segments.
The positions are determined up to translation by these marks and
the vectors. Moving one mark translates the segments on one side
of a cut together. Projecting perpendicular to the translation,
each fiber of the hull has length convex in the moving parameter.
Indeed its upper endpoint is a maximum of affine heights of convex
combinations with fixed projection, and its lower endpoint is a
minimum. Integrating over the fixed projection proves convexity
of volume. Move each mark to a maximizing endpoint in turn. The
result is an abstract tree of segments attached at endpoints,
possibly with extra coincidences. Thus for the upper bound it
suffices to consider such trees.

Write $a_i$ for oriented edge vectors, $D_{ijk}=\det(a_i,a_j,a_k)$.
When adjoining $p+v$ to a polytope containing $p$ in dimension $m$,
the added volume is at most $\|v\|/m$ times its projected volume
on $v^\perp$. Sum pyramids over visible facets, bounding their
heights by the positive normal components of $v$. The corresponding
facets facing $v$ project with disjoint interiors. Approximation
covers lower-dimensional polytopes.

Remove a spatial leaf $k$. By this bound its contribution to six
times hull volume is at most twice its length times the area of
the projection of the remaining tree hull perpendicular to $a_k$.
In this projection remove leaves $j$ successively. Applying the same
bound in dimension two, each contribution is at most
\begin{equation}\label{width}
 \left|\sum_{i\in J}\epsilon_i D_{ijk}\right|,
\end{equation}
where $J$ is the simple path between two vertices realizing the
remaining projected width perpendicular to the projected edge $j$.
The signs orient its edges along that path. The factor twice the
length of $k$ has been included. Each spatial removal uses its
own planar order. Each triple belongs to exactly one group before
restriction to $J$, determined by its first spatial removal and
the earlier planar removal of the two others.

In a branching tree preserve three edges incident to one vertex
while pruning other leaves. After the first spatial removal six
edges remain. In the projection take three successive leaves
outside the preserved tripod. Each time the remaining tree contains
the tripod, so no simple path covers it. This omits three distinct
terms. Repeat for the next two spatial removals, gaining two and
one more omissions respectively. This leaves at most $35-6=29$
terms after taking absolute values.

For a path index edges in traversal order and orient them forward.
All removals can be made at either end. In each group the available
indices $i$ form an interval with $j,k$ outside, so the parity of
sorting $(i,j,k)$ is constant over the group. All traversed edges
have the same orientation relative to the traversal. Consequently
\eqref{width} is bounded by the greater of the total positive mass
and the absolute negative mass of the increasing determinants in
the group. It suffices to bound every form obtained by retaining
one sign class in each mixed group and all terms in each unmixed
group. We first suppose all determinants are nonzero.

\section{The finite certificate for seven steps}

Let $F$ now have increasing coefficients $c_I$ equal to the signs
of retained determinants, zero elsewhere. For every such form,
\begin{equation}\label{trace}
 |F(A)|\le(7R^2/3)^{3/2}\|F\|_* .
\end{equation}
This is the same orthogonalization bound used in Section 3.
A support of size at most thirty gives $\|F\|_*^2\le30$ immediately
by Cauchy--Schwarz and Cauchy--Binet. This covers all branching
trees. For larger supports put
\[
 G_{ij}=\sum_{k<l} c_{ikl} c_{jkl},
\]
where repeated indices give zero and all coefficients extend by
antisymmetry. If $G$ has at most two eigenvalues above $30$, then
$\|F\|_*^2\le30$. Indeed every three-space has a unit vector $u$
in the span of the eigenvectors with eigenvalues at most $30$.
Complete it to an orthonormal basis $u,v,w$ of the three-space.
The pairing of contraction by $u$ with the unit bivector $v\wedge w$
gives $|F(u,v,w)|^2\le u^tGu\le30$.

\begin{lemma}\label{test}
For every nonconstant assignment of signs to the thirty-five
increasing triples, one can choose spatial and planar end removals
so that every retained form has support of size at most thirty
or passes the preceding eigenvalue test.
\end{lemma}
\begin{proof}[Computer-assisted proof]
We describe the exact enumeration implemented in
\texttt{item20\_seven.cpp}. Order triples lexicographically from
zero and fix the last sign positive by simultaneous reversal.
At a partial assignment give a group cost equal to the smaller of
its two assigned sign counts. Every completion omits at least
this many terms in that group.

For an interval $I$, write $\partial I$ for its two ends and
$I-j$ for removal of an end. Let $m(J,j,k)$ be the cost on
the group of sorted triples from $(i,j,k)$, $i\in J$.
Compute the two recursions
\begin{align*}
 D_k(I)&=\max_{j\in\partial I}
       \{m(I-j,j,k)+D_k(I-j)\},\\
 S(I)&=\max_{k\in\partial I}\{D_k(I-k)+S(I-k)\}.
\end{align*}
The initial values are zero for $|I|\le2$ in the first recursion
and $|I|\le3$ in the second. Remaining singleton groups cost zero.
By induction both maxima are realized by end removals. Prune a
branch when $S([0,6])\ge5$. Otherwise branch on the highest
unassigned bit, taking the positive sign first.

For each surviving nonconstant word reconstruct the maximizing
choices, resolving ties to the left. There are at most four mixed
groups since each costs at least one. Loop over all choices of
the sign class to drop in each. If any test fails, repeat the
whole check for that word with planar ties resolved to the right,
keeping spatial ties to the left. The second scheme must then
succeed on every choice.

For support exceeding thirty, compute the characteristic polynomial
of $H=G-30I$ by Newton's identities. With $c_0'=1$ its coefficients
in descending order satisfy
\[
 c_k'=-\frac1k\sum_{j=1}^k c_{k-j}'\operatorname{tr}(H^j).
\]
Accept when there are at most two sign changes after zeros are
removed. Descartes' rule then bounds the number of positive
eigenvalues with multiplicity. All operations are integral, with
exact division checked. The diagonal of $H$ has absolute value
at most $30$, and each off-diagonal entry is a sum of at most
$\binom52=10$ signs. Thus the absolute row sums are at most $90$.
Products in matrix powers and their partial sums through degree
seven are bounded by $90^7$. The coefficient bound
$|c_j'|\le\binom7j90^j$ follows by the spectral theorem. Hence
even partial sums in Newton's identities are bounded by
$7\cdot2^7\cdot90^7<2^{63}$.

\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
Quantity & Count\\
\midrule
Visited search nodes & $1\,047\,531$\\
Complete words covered by pruning & $17\,179\,803\,337$\\
Survivors with cost $0,1,2,3,4$ & $1,\ 35,\ 600,\ 6801,\ 58410$\\
Words needing the second scheme & $2$\\
Support tests ending at size at most thirty & $641\,318$\\
Matrix tests & $234\,559$\\
\bottomrule
\end{tabular}
\end{center}

The surviving words and the pruned completions total $2^{34}$.
The only cost-zero word is the all-positive word. All other
survivors pass, including the two retries. Counts of the tests
include the partial first attempts on those two words.
\end{proof}

\section{Comparison with the convex arc}

\begin{proof}[Proof of Theorem~\ref{seven}]
By the tree reduction, \eqref{trace} and Lemma~\ref{test}, every
branching tree and every mixed-sign path satisfy the second bound
inside the maximum in \eqref{two}. Zero determinants cause no
difficulty by continuity, since two strict opposite signs persist
under small perturbations. A path with one weak sign has volume
at most $C(l)$ by the group estimate and the signed-sum bound
in Theorem~\ref{arc}, reflecting if necessary. Here we use order
independence, since the tree reduction may change the order.
This proves \eqref{two}.

For $n=7$, taking $r_i=\sqrt{7/3}\,R$ in \eqref{min} gives
$6C(l)\le(7R^2/3)^{3/2}\sqrt B$. To see that $B>30$, put
$x=\cot^2(\pi/7)>1$. Expanding $\sin(7t)$ at $t=\pi/7$ and dividing
by $\sin^7 t$ gives $f(x)=7x^3-35x^2+21x-1=0$. But
$f(30/7)<0$ and
\[
 f(x)-f(30/7)=(x-30/7)(7x^2-5x-3/7),
\]
whose second factor is positive for $x\ge1$.
The upper bound follows, with equality for equal lengths by
\eqref{equal}.

Finally take the seven directions $b_j$ of Section 3 with the
prescribed lengths. The increasing unit determinants are positive
and invariant under cyclic index shifts. Normalize them to weights
summing to one. Each index has combined weight $3/7$.
The weighted arithmetic--geometric mean applied to the triple
products of lengths gives
\[
 6C(l)\ge (7/3)^{3/2}\sqrt B\,P^{3/7}.
\]
Under \eqref{product} this dominates the second entry in
\eqref{two}, as required.
\end{proof}

One may use \eqref{min} directly in \eqref{two} even when the
product condition fails. The remaining issue is whether a
nonconvex placement can improve on that value for more disparate
lengths. The interval test controls the number of lost terms.
For such lengths the sizes of those terms matter as well.

\section{A weighted comparison test}

There is a convenient algebraic form of the target when $n=6$
or $7$. Write $e_j$ for the elementary symmetric function of
degree $j$ in the numbers $r_i^2$. Taking imaginary parts of
$\prod_i(\lambda+\mathrm i r_i^2)$ shows that $H(r)^2$ is the
largest positive root $b$ of
\[
 \begin{cases}
 b^2-e_3 b+e_1 e_5=0,&n=6,\\
 b^3-e_3 b^2+e_1 e_5 b-e_1^2 e_7=0,&n=7.
 \end{cases}
\]
Indeed the first positive multiple of $\pi$ attained by the
argument sum as $\lambda$ decreases gives the largest root,
and $b=e_1\lambda^2$. For an upper bound by the optimizing arc
one can now use the minimizing $r$ and replace each coefficient
$c_{ijk}$ in the projection test by $r_i r_j r_k c_{ijk}$,
evaluating on $AD^{-1}$. The trace factor is then one.
A sufficient test is that every retained weighted form in one
scheme have squared comass at most $b$. For instance, by
Cauchy--Binet it suffices that the omitted triples have total
squared weight at least $e_3-b$. The unweighted enumeration
does not verify this weighted condition.

\medskip
\noindent\textit{Verification.}
The Lean file \texttt{Item20Seven.lean} proves the norm identity
for the bivector of an orthonormal pair, the contraction inequality,
the partial-count estimate and the strict trigonometric comparison
$B>30$. The sign classification is an independent C++ computation.
The geometry, minimization, matrix criterion and interpretation of
the enumeration are written arguments.

\paragraph{Reproduction.} The C++17 program is available in the \href{https://github.com/pragyaangaur/discrete-geometry/blob/157a0e17dcf9bb44ddcbc8b9b6ddd0081a180ecc/results/code/item20_seven.cpp}{source repository}. Compile with assertions enabled.

\end{document}